%% file: paper.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{013}
\newcommand{\PLversion}{6.0.5}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={Halving and Intersection Restrictions for Triple Designs on Sixteen Points},pdfauthor={Troy Valiyaparampil},
  pdfsubject={Halving affine hosts, block intersections and adjacent bisections in simple 3-designs on sixteen points.},
  pdfkeywords={block designs, subdesigns, block intersections, bisections, Lee codes, fractional completion, affine groups, MSC 05B05, 05B20}}
\newcommand{\HH}{\mathcal H}
\newcommand{\DD}{\mathcal D}
\title{Halving and Intersection Restrictions\\for Triple Designs on Sixteen Points}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\datatitle}[2]{\par\smallskip\refstepcounter{table}\label{#1}%
  \noindent{\normalfont\small\textbf{Table~\thetable.} #2\par}\smallskip}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\PLdot}[4]{\put(#1,#2){\PLpaint{#3}{\circle*{#4}}}}
\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\begin{document}
\maketitle
\begin{abstract}
In any simple $3$-$(16,7,5)$ design, two distinct blocks meet in at most five points. Deleting any three points therefore leaves the 80 restricted blocks distinct. This follows from incidence counts through points and pairs, without a symmetry hypothesis. The twelve labelled simple $3$-$(16,7,10)$ designs invariant under the specified affine group of order $80$ form one isomorphism class and admit no $3$-$(16,7,5)$ half. We also give restrictions on quartet multiplicities, useful bisections and the block-disjointness graph of a derived design. A simple derived family with twelve triples of multiplicity three admits a bounded rational completion with its 35 blocks fixed at weight one. Lean~4 checks the physical statements. The existence of an eighty-block design remains open.
\end{abstract}
\PLsubjects{block designs, subdesigns, block intersections, bisections, Lee codes, fractional completion, affine groups}{05B05, 05B20}

\section{The selection problem}
A simple $3$-$(16,7,\lambda)$ design on a point set $V$ is a set of seven-element subsets, called blocks, in which each triple of points lies in exactly $\lambda$ blocks. Counting incidences between triples and blocks gives $16\lambda$ blocks. At index five the question is whether one can select 80 distinct blocks with the prescribed counts on all 560 triples. Chee, Colbourn and Kreher list index five as undecided and index ten as attainable \cite{table}. Naki\'c proved that the automorphism group of any index-five design must have order a power of two, allowing the trivial group \cite{nakic}. This still permits an asymmetric selection of blocks from a larger design with an automorphism of order five.

Identify $V$ with the four-dimensional binary vector space, writing its points as integers from 0 to 15 and addition as bitwise exclusive-or. Let $G$ be generated by all translations and the linear map
\[
g=(1\;8\;15\;5\;3)(2\;9\;7\;10\;6)(4\;11\;14\;13\;12).
\]
Section A.3 of Kreher et al.\ \cite{host} gives the index-ten design $\HH_0$ generated under $G$ from the two blocks
\[
\{0,2,3,4,5,9,15\},\qquad \{0,1,2,4,5,10,15\}.
\]
We use \emph{half} for a subfamily that contains each triple five times. Its complement in the host then has the same property.

\begin{theorem}\label{thm:main}
For this fixed labelled action of $G$, there are twelve invariant simple $3$-$(16,7,10)$ designs, all isomorphic to $\HH_0$. No subfamily of any of them is a $3$-$(16,7,5)$ design. The same exclusion holds after any relabelling of the points.
\end{theorem}

\paragraph{How the arguments fit together.}
Sections~\ref{sec:parity} and~\ref{sec:hosts} use the specified affine action.
Sections~\ref{sec:intersections}--\ref{sec:obstruction} work with an arbitrary
hypothetical integral design. The matching bound for six-point overlaps in
Theorem~\ref{thm:matching} is an intermediate step in excluding all such
overlaps in Section~\ref{sec:no-six}. Sections~\ref{sec:cuts}
and~\ref{sec:obstruction} count useful bisections and rule out one joint
profile for adjacent cuts. Section~\ref{sec:derived} assumes balanced
triple counts in a derived family. Section~\ref{sec:fractional-root} gives
a fractional completion of an unbalanced derived family.

\section{A parity certificate for the published design}\label{sec:parity}
Form a set $W$ of triples by adjoining 0 to each of the following five pairs and applying the five powers of $g$:
\[
(1,3),\quad(2,4),\quad(3,4),\quad(1,6),\quad(4,9).
\]
They give 25 distinct triples. Of the 160 blocks of $\HH_0$, exactly 90 contain none of these triples, 20 contain two, 45 contain four, and five contain six. These counts can be checked by generating the two starter orbits. For a shorter check one can discard blocks avoiding 0 and use the $g$-action on the remaining blocks. Choosing the smallest binary mask in each orbit and ordering those masks increasingly gives the fourteen counts
\[
2,\ 4,\ 4,\ 6,\ 2,\ 2,\ 4,\ 4,\ 4,\ 4,\ 4,\ 4,\ 2,\ 4 .
\]
Every count is even. If $\DD\subseteq\HH_0$ were a half, counting incidences of its blocks with $W$ by triples would instead give $5\cdot25=125$. This proves the exclusion for $\HH_0$.

The same certificate gives a local restriction. For any point $x$, translate $W$ by $x$. All 25 translated triples contain $x$; translation permutes the host blocks. Consequently some block of any index-five design through $x$ must lie outside $\HH_0$. In particular at least three blocks lie outside, since two seven-sets cannot cover all sixteen points.

\section{Exhausting the invariant hosts}\label{sec:hosts}
The group consists of the 80 maps $p\mapsto g^i p+t$. On the seven-sets it has 143 orbits of length 80. This can also be seen without a stabilizer search: a nonidentity translation acts in pairs, while an affine element with nontrivial linear part is conjugate to a power of $g$, with one fixed point and three cycles of length five. Neither cycle structure admits an invariant seven-set. The seven orbits of triples also have length 80 by the same reasoning.

An index-ten host must therefore be the union of exactly two distinct block orbits. For a block orbit $O$, let $c(O)$ be its vector of counts through one triple from each of the seven triple orbits. A pair $O,O'$ works exactly when $c(O)+c(O')=(10,\ldots,10)$. Checking the $\binom{143}{2}=10{,}153$ pairs gives twelve. An independently implemented check uses the full vector of 560 counts. To compare the resulting designs, the vectors $1,g1,g^2 1,g^3 1$ give a binary basis. The maps taking this basis to $v,g^j v,g^{2j}v,g^{3j}v$, for $v\ne0$ and $1\le j\le4$, commute with translations up to relabelling and conjugate $g$ to $g^j$. Their images of $\HH_0$ include all twelve labelled designs. Explicit point permutations in the archive certify the equivalences. This proves Theorem~\ref{thm:main}.

\section{Intersection restrictions without symmetry}\label{sec:intersections}
For the rest of the paper, let $\DD$ be a hypothetical simple $3$-$(16,7,5)$ design, and write $\lambda(S)$ for the number of blocks containing a set $S$. Each point lies in $35$ blocks and each pair lies in $14$. For a fixed set $W$, the intersection counts satisfy the classical moment equations \cite{mendelsohn}
\begin{equation}\label{eq:moments}
 \sum_{B\in\DD}\binom{|W\cap B|}{j}=\sum_{\substack{T\subseteq W\\|T|=j}}\lambda(T) \qquad (0\le j\le3).
\end{equation}
One obtains the same formula for blocks containing a prescribed set $X$ by replacing $\lambda(T)$ with $\lambda(X\cup T)$. The count follows by summing the pairs $(T,B)$ with $T\subseteq W\cap B$. The restrictions below use this identity together with the physical locations of the intersections.

\begin{theorem}\label{thm:four}
Every four-set occurs in at most four blocks of $\DD$.
\end{theorem}
\begin{proof}
A triple in $Q$ bounds the multiplicity of $Q$ by five. Suppose $Q$ occurs in five blocks. No block meets $Q$ in exactly three points because the five blocks containing $Q$ exhaust the incidence count for each triple in $Q$. For a fixed $i\in Q$, each of the three pairs $\{i,j\}$ is in nine blocks whose intersection with $Q$ is exactly that pair. There are consequently $35-5-3\cdot9=3$ blocks having $i$ as their sole point of $Q$.

Fix $x\notin Q$, and let $t$ count the blocks through $Q\cup\{x\}$. Among the fourteen blocks through $\{i,x\}$, there are $t$ containing $Q$ and $5-t$ meeting $Q$ in $\{i,j\}$ for each $j\in Q\setminus\{i\}$. Thus $2t-1$ contain $x$ and have $i$ as their sole point of $Q$. This number is between zero and three, so $t$ is one or two. The five blocks through $Q$ contribute $5\cdot3=15$ incidences with the twelve outside points. Exactly three outside points therefore have $t=2$. All three belong to every block with any given sole root. Taking two different sole roots gives six distinct blocks through those three points, contradicting index five.
\end{proof}

\begin{theorem}\label{thm:five}
A five-set occurs in at most three blocks of $\DD$. If it occurs in three, the pairs outside it in those blocks are pairwise disjoint. If a six-set occurs in two blocks, no block meets it in exactly five points.
\end{theorem}
\begin{proof}
Fix a five-set $W$ and write $j=|W\cap B|$ for a running block $B$. The polynomial
\[
 j(j-2)(j-3)=6\binom j3-4\binom j2+2j
\]
is nonnegative for $0\le j\le5$. Its sum is $6\cdot50-4\cdot140+2\cdot175=90$ by \eqref{eq:moments}. Each block containing $W$ contributes $30$, so there are at most three. If there are three, no block meets $W$ in one or four points because those two intersection sizes make positive contributions as well.

Suppose some $x\notin W$ belongs to at least two of the blocks containing $W$. Among the blocks containing $x$, let $n_j$ count intersections of size $j$ with $W$, and put $t=n_5$. Equation \eqref{eq:moments} restricted to those blocks gives
\[
 2n_2+3n_3+5t=70,\qquad n_2+3n_3+10t=50.
\]
Hence $3n_3+15t=30$, so $t=2$ and $n_3=0$. Choose $y$ outside the union of the three blocks containing $W$, which together use at most eleven points. In particular $y\notin W$ and $y\ne x$. Each block containing $x,y$ now meets $W$ in zero or two points. The sum of those intersection sizes must be even, whereas the five triples $\{x,y,w\}$ for $w\in W$ give the sum $25$. This contradiction proves disjointness. For the final claim, a block meeting a twice-covered six-set in five points would give a third block on those five points. The two blocks through the six-set have a common point outside those five, contrary to disjointness.
\end{proof}

\begin{theorem}\label{thm:matching}
The graph whose vertices are the $80$ blocks of $\DD$, with an edge when two blocks meet in six points, is a matching together with its isolated vertices. For at least $80$ of the $120$ unordered point pairs, exchanging the two points never takes one block of $\DD$ to a different block of $\DD$.
\end{theorem}
\begin{proof}
If $A$ had six-point intersections with two distinct blocks $B,C$, then $A\cap B$ and $A\cap C$ would overlap in at least five points inside $A$. Choose five of those points. The three blocks containing them are exactly $A,B,C$ by Theorem~\ref{thm:five}. The intersections of $A$ with $B$ and $C$ must each be just those five points, a contradiction. There are therefore at most forty graph edges. Each edge specifies one pair, consisting of the unique point in each endpoint block absent from the other. Every exchange giving a different block comes from such an edge, so at least $120-40=80$ pairs have the stated property. Equivalently, the two families obtained by taking blocks through each of these points and removing that point share no physical six-set.
\end{proof}

\input{max-overlap}

\section{Four blocks through a quartet}
\begin{theorem}\label{thm:doubles}
If a four-set $Q$ occurs in exactly four blocks of $\DD$, at most three points outside $Q$ occur in exactly two of the four blocks.
\end{theorem}
\begin{proof}
Call the four blocks through $Q$ the anchors. For each $i\in Q$, exactly one block meets $Q$ in $Q\setminus\{i\}$ because this triple occurs five times. Inclusion-exclusion gives $35-3\cdot14+3\cdot5-4=4$ blocks whose sole root is $i$. For an outside point $x$, write $t$ for its anchor degree and $u_i$ for its degree in the unique block missing only root $i$. Put $u=\sum_{i\in Q}u_i$, and let $s_i$ be the number of blocks containing $x$ with sole root $i$. For the three triples $\{i,j,x\}$ with $j\in Q\setminus\{i\}$, the anchors contribute $3t$, the three-root blocks $2(u-u_i)$, and the exact-pair blocks the remaining $15-3t-2(u-u_i)$. The fourteen blocks through $\{i,x\}$ thus give
\begin{equation}\label{eq:single-root}
 s_i+1+u_i=2t+u,\qquad s+4=8t+3u,\qquad s=\sum_{i\in Q}s_i.
\end{equation}

Suppose there are four outside points of anchor degree two, and choose any four of them as $D$. For each of these points, $s_i\le4$ and \eqref{eq:single-root} give $u-u_i\le1$, hence $u\le1$. If any point in $D$ has $u=1$, it is omitted by just one of the sixteen one-root blocks. Each of two other points in $D$ is omitted by at most four. These three points then lie together in at least seven blocks, a contradiction. Thus the three-root blocks avoid $D$, and each point of $D$ is omitted once within each group of four blocks with a given sole root.

Consider two points of $D$, and let $c$ count the groups in which their two omissions coincide. Choosing a third point of $D$ yields a triple with at least $4+c$ occurrences in the one-root blocks. Hence $c\le1$. For the pair of points, sum its triple counts with the four roots. The total is $20$. Blocks containing an even number of roots contribute evenly, and the three-root blocks avoid $D$. Within each one-root group two blocks contain the pair if the omissions differ, and three if they coincide. The one-root contribution is $8+c$, so $c$ is even and therefore zero. All four omissions in a group are different. Every one-root block thus meets $D$ in exactly three points.

Let $E$ be the eight points outside $Q\cup D$, and take $x\in E$. For blocks containing $x$, put $j=|B\cap D|$. The index and lower incidence counts give
\[
 \sum_{B\ni x}\left(\binom j2-j+1\right)=6\cdot5-4\cdot14+35=9.
\]
All summands are nonnegative. The one-root blocks through $x$ contribute one apiece at $j=3$, and the three-root blocks contribute one apiece at $j=0$. Therefore $s+u\le9$, which with \eqref{eq:single-root} gives $2t+u\le3$. For each $d\in D$, sum the four triple counts of $\{i,x,d\}$ over $i\in Q$. As before, the only possibly odd contribution comes from one-root blocks. Summing their even counts over $d$ gives $3s$ even. If $2t+u=3$, then \eqref{eq:single-root} gives $s=2t+5$, which is odd. Thus $2t+u\le2$ at every $x\in E$.

The anchors contribute twelve incidences with outside points, eight of them with $D$, so $\sum_{x\in E}t=4$. The four three-root blocks each contribute four points to $E$, so $\sum_{x\in E}u=16$. The sum of $2t+u$ on $E$ is therefore $24$, greater than $2|E|=16$. This contradiction proves the claim.
\end{proof}

\section{A residual incidence identity}
Fix any quartet $Q$. For $j=0,\ldots,4$, let $M_j$ be the incidence matrix with rows indexed by the twelve outside points and columns by blocks meeting $Q$ in $j$ points. Put $G_j=M_jM_j^{T}$, where $T$ denotes transpose. On distinct outside points $x,y$, the entrywise sums $\sum_j(G_j)_{xy}$ and $\sum_j j(G_j)_{xy}$ are $14$ and $20$. The second counts the triples obtained by adding a root to $\{x,y\}$. On the diagonal the corresponding sums are $35$ and $56$, counting blocks through $x$ and incidences with pairs consisting of $x$ and a root. Subtracting the weighted sum from twice the unweighted sum gives
\begin{equation}\label{eq:gram}
 2G_0=8J+6I+2G_4+G_3-G_1,
\end{equation}
where $J$ is the all-ones matrix and $I$ is the identity on the outside points. The pair counts on the zero-root layer follow from the one-, three- and four-root layers. The two-root layer cancels from the calculation.

\section{Many useful bisections}\label{sec:cuts}
For a point set $S$ of size eight let $h_i(S)$ count blocks meeting $S$ in exactly $i$ points. The unordered split $\{S,S^{c}\}$ is \emph{useful} if $h_0=h_7=0$ and $h_1,h_6\le1$. Complementing the side reverses the histogram. Two distinct bisections are \emph{adjacent} if sides can be chosen that meet in seven points. They differ by a single exchange, and together mark cells of sizes $7,1,1,7$.
Figure~\ref{fig:cuts} shows why each adjacent pair contributes twice to the count below.

\begin{center}
\setlength{\unitlength}{1pt}\small
\begin{picture}(450,58)
\PLat{22}{29}{$S_p$}\PLat{22}{9}{$S_q$}
\PLat{121}{50}{$F$}\PLat{220}{50}{$p$}\PLat{249}{50}{$q$}
\PLat{348}{50}{$V\setminus (F\cup\{p,q\})$}
\PLbar{54}{2}{134}{14}{ice}
\PLdot{64}{9}{sea}{5}
\PLdot{83}{9}{sea}{5}
\PLdot{102}{9}{sea}{5}
\PLdot{121}{9}{sea}{5}
\PLdot{140}{9}{sea}{5}
\PLdot{159}{9}{sea}{5}
\PLdot{178}{9}{sea}{5}
\PLbar{54}{22}{134}{14}{ice}
\PLdot{64}{29}{sea}{5}
\PLdot{83}{29}{sea}{5}
\PLdot{102}{29}{sea}{5}
\PLdot{121}{29}{sea}{5}
\PLdot{140}{29}{sea}{5}
\PLdot{159}{29}{sea}{5}
\PLdot{178}{29}{sea}{5}
\put(220,9){\circle{5}}
\PLbar{211}{22}{18}{14}{ice}
\PLdot{220}{29}{hot}{5}
\PLbar{240}{2}{18}{14}{ice}
\PLdot{249}{9}{hot}{5}
\put(249,29){\circle{5}}
\put(291,9){\circle{5}}
\put(310,9){\circle{5}}
\put(329,9){\circle{5}}
\put(348,9){\circle{5}}
\put(367,9){\circle{5}}
\put(386,9){\circle{5}}
\put(405,9){\circle{5}}
\put(291,29){\circle{5}}
\put(310,29){\circle{5}}
\put(329,29){\circle{5}}
\put(348,29){\circle{5}}
\put(367,29){\circle{5}}
\put(386,29){\circle{5}}
\put(405,29){\circle{5}}
\end{picture}
\end{center}
\figtitle{fig:cuts}{Adjacent cuts. Solid dots form the chosen side in each row. The cuts share $F$ on those sides and a second seven-set on the complementary sides.}

Cameron and Soicher developed block intersection polynomials for bounding the distribution of block intersections with a fixed point set \cite{cameron-soicher}. Soicher extended the method to higher-order intersection numbers \cite{soicher}. We sum a quadratic function of the ordinary intersection counts over all bisections by turning it into a weight on pairs of blocks. These bounds apply to every hypothetical design, including those with trivial automorphism group under Naki\'c's theorem \cite{nakic}.

\begin{theorem}\label{thm:useful}
Among the $6{,}435$ unordered bisections of the point set of $\DD$, at least $735$ are useful. At least $200$ unordered pairs of distinct useful bisections are adjacent.
\end{theorem}
\begin{proof}
Suppress $S$ in $h$ and write $\overline h_i=h_{7-i}$. Let $T(h)$ be the sum over unordered pairs of distinct blocks of a symmetric weight $w(i,j)$, where $i,j$ are the two intersection sizes with $S$. Table~\ref{tab:weights} gives its nonzero entries for $i\le j$.
\[
\begin{array}{c|rrrrrr}
(i,j)&(0,0)&(0,1)&(0,3)&(0,7)&(1,1)&(1,6)\\ \hline
w(i,j)&176&21&-8&-78&-12&5 .
\end{array}
\]
\datatitle{tab:weights}{Weights for a pair of blocks on one side of the cut.}
Give the bisection the score
\[
P(h)=16+300(h_0+h_7)-8(h_1+h_6)+T(h)+T(\overline h).
\]
The four binomial moments of $h$ in \eqref{eq:moments} are $(80,280,392,280)$. They imply
\[
6(h_0+h_7)+3(h_1+h_6)+h_2+h_5=32.
\]
To check the score bound, take $a=h_0,b=h_1,c=h_6,d=h_7$ in their finite nonnegative ranges given by this equation. The moments determine
\[
h_2=16-10a-4b+c+4d,\qquad h_3=24+20a+6b-4c-15d,
\]
and determine $h_5,h_4$ by reversing $(a,b,c,d)$. Discard negative middle entries and evaluate $P(h)$, using $h_i(h_i-1)/2$ for equal-size pairs and $h_i h_j$ for unequal-size pairs. This gives $P(h)\le0$ on every non-useful histogram.

\begin{samepage}
\noindent Table~\ref{tab:scores} lists the three useful histograms up to reversal.
\begin{center}
\begin{tabular}{c|r}
$(h_0,h_1,h_2,h_3,h_4,h_5,h_6,h_7)$ & $P(h)$\\ \hline
$(0,0,16,24,24,16,0,0)$ & 16\\
$(0,0,17,20,30,12,1,0)$ & 8\\
$(0,1,13,26,26,13,1,0)$ & 10 .
\end{tabular}
\end{center}
\datatitle{tab:scores}{The score of each useful histogram.}
\end{samepage}

We now sum $P$ over the bisections. A fixed heptad meets respectively $9,252,252,9$ oriented eight-sets in $0,1,6,7$ points. For a pair of distinct heptads with overlap $\ell$, the sum of $w$ over the oriented eight-sets is
\[
p(\ell)=668-308\ell+68\binom{\ell}{2}-12\binom{\ell}{3}.
\]
Indeed, the cells common to both, exclusive to either, and outside both have sizes $\ell,7-\ell,7-\ell,2+\ell$. For each $a+b+c+d=8$, multiply the four binomial coefficients choosing $a,b,c,d$ from those cells by $w(a+b,a+c)$. The resulting sums for $\ell=0,\ldots,6$ are $668,360,120,-64,-204,-312,-400$, the values of $p$.

For a fixed block, the overlap moments against the other 79 blocks are $79,238,273,140$, by \eqref{eq:moments} with $W$ that block and its own contribution removed. The sum of $p$ over the other blocks is therefore $-3{,}648$. The unordered block pairs contribute $-145{,}920$ to the sum of $T(h)+T(\overline h)$ over the unordered cuts, because that expression considers both orientations once. The full sum is
\[
16\cdot6{,}435+300\cdot720-8\cdot20{,}160-145{,}920=11{,}760.
\]
At most 16 comes from each useful cut and at most zero from every other cut. This gives at least $735$ useful cuts.

Each useful cut contains $16$ seven-sets in its two sides. None is a block, so at most $\binom{16}{7}-80=11{,}360$ distinct seven-sets can be used in this count. A seven-set contained in the sides of $r\ge1$ useful cuts witnesses $\binom r2\ge r-1$ adjacent pairs. Thus the number of witnesses, counted with their seven-sets, is at least $16\cdot735-11{,}360=400$. Distinct cuts sharing one such seven-set share exactly two, one on each matching side, and the remaining two cells are singletons. Each adjacent pair is counted twice. This gives at least $200$ pairs.
\end{proof}

\section{An impossible profile at adjacent cuts}\label{sec:obstruction}
Orient adjacent cuts as $F\cup\{p\}$ and $F\cup\{q\}$ with $|F|=7$. For each of the four possibilities for which of $p,q$ a block contains, count its intersection sizes with $F$ as in Table~\ref{tab:joint}.

\begin{theorem}\label{thm:adjacent-obstruction}
The four layers of $\DD$ cannot have the following joint profile. Both cut histograms for this profile would be $(0,0,16,24,24,16,0,0)$.
\[
\begin{array}{c|rrrrrrrr}
\text{Points contained from }\{p,q\} &0&1&2&3&4&5&6&7\\ \hline
\text{Neither}&0&0&9&3&3&9&0&0\\
p\text{ only}&0&0&0&21&0&0&0&0\\
q\text{ only}&0&0&0&21&0&0&0&0\\
\text{Both}&0&7&0&0&7&0&0&0
\end{array}
\]
\end{theorem}
\datatitle{tab:joint}{The forbidden joint profile. Column $j$ counts blocks meeting $F$ in $j$ points.}
\paragraph{Reading the two cut histograms.}
Write $S_p=F\cup\{p\}$ and $S_q=F\cup\{q\}$ for the chosen sides.
Table~\ref{tab:sides} records the memberships in Figure~\ref{fig:cuts}.
\begin{center}
\begin{tabular}{l|cccc}
 & $F$ & $\{p\}$ & $\{q\}$ & $V\setminus(F\cup\{p,q\})$\\ \hline
In $S_p$ & \checkmark & \checkmark & & \\
In $S_q$ & \checkmark & & \checkmark &
\end{tabular}
\end{center}
\datatitle{tab:sides}{The two sides differ only at the two singleton cells.}
For $S_p$, move the $p$-only and both rows one column to the right,
then add all four rows. For example, $h_4(S_p)=3+21=24$, from the
neither row in column four and the $p$-only row in column three.
For $S_q$, interchange the roles of $p$ and $q$. The two single-root
rows have the same entries, so both cuts have the same histogram.
Each histogram records one cut. The excluded profile specifies both
cuts on the same blocks.

\begin{proof}
For a pair $e$ in $F$ let $z_j(e)$ count blocks with neither root that contain $e$ and meet $F$ in $j$ points. If $w$ blocks through both roots contain $e$, they each meet $F$ in four points, and each single-root layer has $5-w$ blocks containing $e$, all meeting $F$ in three points. The five triples obtained by adding one point of $F$ to $e$ give $25$ incidences. The three rooted layers account for $2w+2(5-w)=10$, so
\[
z_3(e)+2z_4(e)+3z_5(e)=15.
\]
Summing over the six pairs through a point $i\in F$ and dividing by two gives $z_3(i)+3z_4(i)+6z_5(i)=45$, with the analogous point counts. Every $z_3(i)$ is divisible by three. Since there are three size-three projections, all three are copies of the same triple $T$. The pair equation now gives $3\mid z_4(e)$ for every pair $e$, so the three size-four projections are also copies of a single set $Q$.

Divide the point equation by three and take it modulo two. Every point of $F$ lies in exactly one of $T,Q$. A point of $T$ must then belong to seven of the nine size-five projections. The pair equation requires four occurrences for each pair of $T$. Two subsets of size seven of the nine distinct blocks have at least five common blocks. This is a contradiction, and the reasoning allows repeated projections of distinct blocks.
\end{proof}

\input{derived}

\section{A fractional completion with an unbalanced derived family}\label{sec:fractional-root}
Fix the point $15$ as a root and let $U=\{0,\ldots,14\}$. If the $35$ blocks through $15$ have weight one, the corresponding six-sets on $U$ must cover each pair five times. For a triple $T\subset U$ let $c(T)$ count its occurrences in these six-sets. A fractional completion assigns a rational weight $w_B\in[0,1]$ to each seven-set $B\subset U$ so that
\[
 \sum_{\substack{B\subset U,\ |B|=7\\T\subseteq B}}w_B=5-c(T)\qquad (T\subset U,\ |T|=3).
\]
Restoring the root to the prescribed six-sets gives all 560 physical triple equations. Pairs on $U$ give the equations for the 105 triples containing $15$. The other 455 equations are displayed above. Fractional clique decompositions are a standard relaxation of design completion. The large-index extension results of Dukes, Feng and Ling \cite[Corollary 2.4]{dukes-feng-ling} concern a different regime. Here the index is fixed at five and each individual heptad has cap one.

\begin{theorem}\label{thm:fractional-root}
There is a simple $2$-$(15,6,5)$ design whose triple multiplicities are one for 222 triples, two for 221 triples and three for 12 triples, with a fractional completion at index five. There is such a completion with precisely 443 positive weights away from the root, all with common denominator $519{,}813{,}860{,}918$.
\end{theorem}
\begin{proof}
Use the 35 six-sets reconstructed from Polak's representative. Number the seven cyclic shifts of the row in \cite[eq.~(8.13)]{polak} from 0 to 6, their negatives from 7 to 13, and the zero word by 14. More explicitly, if $a_r$ is 0 at $r=0$, 1 at $r\in\{1,2,4\}$ and 3 otherwise, shift $i$ has coordinate $j$ equal to $a_{i+j\bmod 7}$. Keep the 21 six-sets avoiding point 14. In the 14 six-sets that contain point 14, apply the relabelling $(1\;3)(2\;5)(8\;10)(9\;12)$ while fixing point 14. Two of those six-sets remain in the family and twelve are replaced. The new family has 35 distinct six-sets. The pair and triple counts in the theorem can be computed directly from them. In particular $\{0,2,8\}$ occurs three times.

\newpage
Write $D=519{,}813{,}860{,}918$. The file \texttt{positive-13.json} records the 35 six-sets and 443 pairs $(m(B),n_B)$, where $m(B)=\sum_{i\in B}2^i$ and $w_B=n_B/D$. Unlisted exterior weights are zero. Verification checks that the listed masks are distinct seven-sets on $U$, that $0<n_B<D$, and that their weighted incidence sum at every triple on $U$ is $(5-c(T))D$. With the pair counts on the 35 six-sets this certifies all 560 equations over the integers. Tallying the root blocks through each of the $\binom{15}{3}=455$ ordinary triples gives the three counts above. The Lean existence statement requires a triple of multiplicity at least three. The histogram, exterior support size and common denominator describe this particular certificate.
\end{proof}

Thus the exact triple equations with box constraints and a whole unit-weight unbalanced neighbourhood are jointly feasible. An integral completion of these prescribed blocks would have to choose 45 distinct blocks avoiding the root, each with weight one. Whether this neighbourhood extends integrally, or any other neighbourhood yields the sought eighty-block design, remains open.

\section*{Related work}
Naki\'c's restriction concerns automorphisms of the prospective half
\cite{nakic}. The affine action in Theorem~\ref{thm:main} belongs to
the host \cite{host}. The parity count tests even a half with no
symmetries. For the unrestricted problem, the intersection method
of Cameron and Soicher \cite{cameron-soicher,soicher} gives a different way to narrow the
search. Sections~\ref{sec:cuts} and~\ref{sec:obstruction} use the
distribution over all cuts and then compare two adjacent ones.

\section{Concluding remarks}
Suppose $\DD$ is \emph{any} simple $3$-$(16,7,5)$ design. Under a uniformly random permutation $\pi$ of the points, a given seven-set lands on any fixed seven-set with probability $1/\binom{16}{7}$. Therefore
\[
\mathbb E\,|\DD\cap\pi\DD|=\frac{80^2}{11{,}440}<1.
\]
For some permutation the intersection is empty. The union $\DD\cup\pi\DD$ is a simple index-ten design containing $\DD$. Thus unrestricted existence is equivalent to existence of a halvable simple index-ten host. Theorem~\ref{thm:main} removes one isomorphism class of hosts, and Theorems~\ref{thm:four}--\ref{thm:adjacent-obstruction} give necessary conditions on any candidate half. The adjacent bisections can be fixed by relabelling before searching for blocks, and the displayed joint profile can be omitted from that search. The existence question remains open.

\clearpage
\section*{Verification}

Lean~4 checks the physical point and block statements in the host, intersection, bisection and pentagon theorems, including the new block-intersection bound and injectivity after deletion, the score sum on actual bisections, the adjacency count, and the joint profile obstruction. It also checks the affine enumeration and isomorphisms, the exterior-block conclusion, the disjoint-copy construction, the diagonal and off-diagonal equations underlying \eqref{eq:gram}, and the bounded fractional witness on actual point sets. The audited theorem dependencies use classical choice, propositional extensionality and quotient soundness. Independent programs check the four overlap profiles, the affine calculations, bisection weights, labelled path extensions, signed pentagon certificate and all 560 equations of the fractional witness. The reduction to Lee distance is checked on physical blocks. Polak's code classification and Eslami's integral extension calculation are cited results. Historical priority for the application-specific results remains unresolved.

The source archive includes proofs and replay instructions. For the twelve isomorphisms see \texttt{checks/permutations.json}.
The fractional witness is \href{https://github.com/troytsv/project-lemma/blob/simple-three-design-v6.0.5/problems/013-simple-three-design/checks/unbalanced/positive-13.json}{\texttt{checks/unbalanced/positive-13.json}}.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/simple-three-design-v6.0.5}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation and requested formal verification. AI systems in OpenAI Codex identified the source construction, developed the arguments, found the rational completion, wrote the checkers and Lean proofs, and drafted the paper. GPT-6.2 Sol contributed to the earlier enumerations and proofs.

\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}

%% file: max-overlap.tex
\section{Distinct blocks have at most five points in common}\label{sec:no-six}
\begin{theorem}\label{thm:no-six}
In any simple $3$-$(16,7,5)$ design, two distinct blocks meet in at most five points. In particular, deleting any set of at most three points from every block leaves all 80 resulting sets distinct.
\end{theorem}
\begin{proof}
Assume that two blocks are $K\cup\{x\}$ and $K\cup\{y\}$, where $|K|=6$. Theorems~\ref{thm:five} and \ref{thm:matching} imply that these are the only blocks containing $K$ and that every remaining block meets $K$ in at most four points. Let $S_j$ be the family of remaining blocks meeting $K$ in $j$ points, and let $n_j(R)$ count those containing $R$. Write $n_j(uz)$ for $n_j(\{u,z\})$, and likewise for other marked sets. Let $O$ be the eight points outside $K\cup\{x,y\}$.

Equation~\eqref{eq:moments} gives the moments $(78,198,180,60)$ for the layer sizes, and $(34,78,60)$ for the blocks containing either endpoint. The layer sizes are $(k,18-4k,6k,60-4k,k)$, where $0\le k\le4$. Each endpoint row has the form $(a,6-3a-b,12+3a+3b,16-a-3b,b)$ with $0\le a,b\le k$ and each count between zero and its layer size. In each layer the joint count lies between the maximum of zero and the sum of the endpoint counts minus the layer size, and the minimum of the endpoint counts. The joint row has zeroth and first moments 14 and 30. Enumerating those integer ranges gives the four possibilities in Table~\ref{tab:overlap}, up to interchanging $x$ and $y$. The joint row is $(0,0,12,2,0)$ throughout.
\[
\begin{array}{c|cc}
k & (n_j(x))_{j=0}^4 &(n_j(y))_{j=0}^4\\ \hline
3 &(0,6,12,16,0)&(2,0,18,14,0)\\
3 &(1,3,15,15,0)&(1,3,15,15,0)\\
4 &(1,2,18,12,1)&(2,0,18,14,0)\\
4 &(2,0,18,14,0)&(2,0,18,14,0)
\end{array}
\]
\datatitle{tab:overlap}{Endpoint profiles when two blocks share six points.}
For a set of marked points $R$, abbreviate $r_R=n_0(R)$, $t_R=n_1(R)$ and $c_R=n_4(R)$. For a single point $z\in O$ the moments are $(35,84,75)$, and for any two distinct points $u,v$ outside $K$ they are $(14,30)$. The latter pair cannot be contained in either of the two original blocks. Linear combinations of the moments give
\begin{align}
t_z+3r_z+c_z&=12,& n_2(z)+3&=3(r_z+c_z),\label{eq:no-six-point}\\
n_2(uv)+3r_{uv}+2t_{uv}&=12+c_{uv}.\label{eq:no-six-pair}
\end{align}
The joint row also gives $3\le n_2(xyz)\le5$ for $z\in O$: the triple has five containing blocks and at most two of them lie outside $S_2$.

\emph{The two rows with $k=3$.} A unique $Z\in S_0$ avoids both endpoints, so $Z$ is a seven-set in $O$. Let $p$ be the point of $O$ outside $Z$. Every block in $S_1$ contains exactly one endpoint. Every block in $S_2$ contains at least one, and blocks in $S_4$ avoid both. Adding \eqref{eq:no-six-pair} for $xz,yz$ and subtracting $n_2(z)$ by \eqref{eq:no-six-point} yields
\[
 n_2(xyz)+c_z=3+3\mathbf1_{z\in Z}.
\]
Here $r_{xz}+r_{yz}=r_z-\mathbf1_{z\in Z}$ and $t_{xz}+t_{yz}=t_z$. Thus $c_z\ge1$ for $z\in Z$ and $c_p=0$. At $p$ we have $t_p+3r_p=12$, $t_p\le6$ and $r_p\le2$. Both bounds are attained, so all six blocks of $S_1$ and the two blocks of $S_0$ other than $Z$ contain $p$. For $z\in Z$, the pair equation with $p$ now gives
\[
 n_2(pz)=3r_z+2c_z-9\ge0.
\]
As $c_z\ge1$, this implies $r_z+c_z\ge4$. Summing over $Z$ requires at least 28 incidences. The three blocks of $S_0$ supply $7+5+5$ on $Z$, and the three blocks of $S_4$ supply at most $3\cdot3$. The total is at most 26.

\emph{The unequal rows with $k=4$.} Again one block $Z\in S_0$ avoids both endpoints. The other three each contain six points of $O$, hence at least five of $Z$. The four blocks contribute at least 22 incidences on the seven points of $Z$, so some $z\in Z$ belongs to all four. Equation~\eqref{eq:no-six-point} at $z$ gives $t_z=c_z=0$ and $n_2(z)=9$. The two zero-layer pair counts are $r_{xz}=1$ and $r_{yz}=2$. Equation~\eqref{eq:no-six-pair} then gives $n_2(xz)=9$ and $n_2(yz)=6$. By inclusion--exclusion, at least six blocks of $S_2$ contain the triple $xyz$.

\emph{The equal rows with $k=4$.} All four blocks of $S_0$ contain exactly one endpoint, those of $S_1$ and $S_4$ avoid both, and every block in $S_2$ contains at least one endpoint. As in the first case, adding the pair equations and subtracting the point count gives $n_2(xyz)=27-6r_z-3c_z$ for each $z\in O$. Its divisibility by three and the triple bound of five give $n_2(xyz)\le3$. Summing over $O$ gives at most 24. Yet the twelve blocks of $S_2$ containing $xy$ each contain three points of $O$, giving 36 incidences.

All four possibilities are excluded. Finally, two distinct seven-sets meeting in at most five points differ on at least four points. If deleting a common set of points made them equal, that set would have to contain all those differences. This is impossible with at most three deletions.
\end{proof}

This excludes every pair of blocks that differ by a single exchange. In the binary incidence-vector formulation, it requires minimum Hamming distance at least four. The triple counts are still required, and the existence of a design remains open.

%% file: derived.tex
\section{The disjointness graph of a balanced derived design}
\label{sec:derived}
Choose a point of a hypothetical index-five design and delete it from every block through it. This gives a simple $2$-$(15,6,5)$ design: a pair in the remaining point set extends to a triple with the chosen point. Its 35 blocks contain a total of 700 triple occurrences on 455 possible triples. The closest possible multiplicities to their mean are one and two. In the terminology of almost designs, the additional hypothesis below makes the derived family a $3$-adesign \cite{michelwang}.

\begin{theorem}\label{thm:pentagons}
Let $\mathcal E$ be a simple $2$-$(15,6,5)$ design in which each triple belongs to one or two blocks. Join two blocks when they are disjoint. The resulting graph is a disjoint union of seven cycles of length five.
\end{theorem}

\begin{proof}
Fix a block $A$. As $B$ ranges over the other 34 blocks, put $j=|A\cap B|$. The point replication number is 14. Thus $\sum j=78$ and $\sum\binom{j}{2}=60$, giving $\sum j^2=198$. For each possible $j$,
\[
 \binom{j}{3}-(j^2-2j)/3=j(j-2)(j-3)/6\ \geq\ 0 .
\]
Each row therefore has $\sum\binom{j}{3}\geq14$. Exactly 245 triples occur twice. Summing the row totals counts each such triple twice, giving $490=35\cdot14$. Equality in every row forces $j\in\{0,2,3\}$. The three intersection counts in each row are $2,18,14$. The disjointness graph is consequently a union of cycles. Three distinct blocks have at most two points in common.

Follow one cycle. If $A,B,C$ are consecutive, the two disjoint six-sets $A,B$ leave three points. The block $C$ contains all three, together with three points of $A$. This gives at most twenty choices for the next block. Put the first two blocks at $\{0,\ldots,5\}$ and $\{6,\ldots,11\}$. Relabel points with identical membership in the preceding blocks so that the chosen labels in each class come first. A single ordering by membership in the full sequence, with earlier blocks taking precedence, achieves these choices simultaneously.

For a block $S$ write $m(S)=\sum_{i\in S}2^i$. Checking the twenty choices at each step against pair intersections and the triple cap gives the following successive masks on an open path:
\[
 63,\quad 4032,\quad 28679,\quad 504,\quad 7683,\quad 24780,\quad 4913 .
\]
At the fifth position there is one further choice, $32256$, which closes a pentagon. At each other position there is just the displayed continuation. A closure at length three, four, six or seven is impossible.

It remains to exclude the displayed open path of length seven. A further block must meet each interior block in two or three points, as both of its disjoint neighbours are already present. It may meet an endpoint in zero, two or three points. A triple already covered twice cannot be used again. These tests leave 863 possible exterior six-sets.

The file \texttt{checks/balanced/open\_price.json} assigns integer prices to 108 points, pairs or triples. All unlisted prices are zero. The price of a block is the sum of the prices of the subsets it contains. For each priced subset subtract its occurrences in the seven fixed blocks from its allowed total. The total is 14 for a point, five for a pair, and one or two for a triple. For a positive price use the smallest allowed remaining count, bounded below by zero; for a negative price use the largest. Summing gives an exterior score of at least $-361$. Direct evaluation of the block prices gives an upper bound of $-13$ for each eligible six-set. The 28 exterior blocks could therefore contribute at most $-364$, a contradiction. Every cycle longer than seven would contain an induced open path of seven vertices. Only cycles of length five remain.
\end{proof}

\newpage
\paragraph{From pentagons to Lee codes.} Within one pentagon, a point belongs to at most two blocks. Each of the fifteen points belongs to exactly two since the five blocks contain 30 point occurrences. Label the five classes of such pairs around the complementary pentagon. The blocks are unions of adjacent classes. A pair of symbols at cyclic distance $d$ occurs together in $2-d$ blocks from this pentagon. Thus the pair index five corresponds to total Lee distance $14-5=9$ across the seven coordinates. Polak classified the length-seven Lee codes of size fifteen and minimum distance nine over $\mathbb Z/5\mathbb Z$ \cite[Section 8.3]{polak}. His classification is an external result. The assertion in Theorem~\ref{thm:pentagons} is that the triple multiplicities and the pair index force the pentagons in the first place.

In Polak's representative the fifteen words are the zero word, the seven cyclic shifts of one row, and their negatives \cite[eq.~(8.13)]{polak}. In particular, the point permutation has two cycles of length seven and fixes the zero word. Shifting the seven coordinates permutes each set of rows cyclically and fixes zero. This gives an automorphism of order seven of the reconstructed block family. Lee equivalences permute the coordinate pentagons and preserve their adjacency classes, so they induce isomorphisms of these families. Eslami reports that none of the derived designs in her enumeration, including those with an automorphism of order seven, extends to a $3$-$(16,7,5)$ design \cite[p.~222]{eslami}. Combining the two published classifications with Theorem~\ref{thm:pentagons}, every point of a hypothetical design belongs to a quartet occurring zero times or at least three times. This application concerns symmetry of the derived family and permits an asymmetric parent.